\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.96in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Joint concavity of Gaussian spin glass pressure in the interaction variances},pdfauthor={Yan Ru Pei},pdfkeywords={Gaussian spin glass, quenched pressure, concavity, Brascamp-Lieb inequality, Edwards-Anderson model, mixed p-spin model}}
\newcommand{\E}{\mathbb E}

\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Joint concavity of Gaussian spin glass pressure\\in the interaction variances}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25120695}\end{center}
\begin{abstract}
For a finite Ising system whose interactions are independent centered Gaussians, we prove that the expected log partition function is jointly concave in all interaction variances. The proof conditions the disorder on two Gibbs samples. A symmetry exchanging the samples centers a linear statistic, and the Brascamp--Lieb inequality bounds its conditional variance. The argument also applies to finite spherical mixed spin models. For simple graphs of bounded degree we obtain uniform strong concavity on bounded variance intervals and a quantitative pressure gap from the complete graph at fixed total variance. Permutation averaging gives exact superadditivity for mixed Ising models with distinct indices, including odd interaction orders. Finally, a nonvanishing second moment of the zero-field site overlap forces a positive mean overlap in a common Gaussian field whose variance is inversely proportional to the number of sites.
\end{abstract}

\section{Introduction}

Suppose a fixed total variance is divided among independent centered Gaussian bonds on unordered pairs of Ising spins. Zero variances are allowed. Which allocation gives the largest expected log partition function? We show that the uniform allocation on the complete graph maximizes this pressure. For a graph of bounded degree with a positive density of edges per site, each of fixed positive variance, the gain over the original sparse allocation is of order the number of sites. Both conclusions follow from the curvature of the pressure when the variances may vary independently.

Let $X_i(\sigma)=\prod_{x\in A_i}\sigma_x$ for a finite list of subsets of $\{1,\ldots,N\}$, and let $J_i$ be independent standard normal variables. Write
\begin{equation}\label{eq:model}
 Z_b(J)=\sum_{\sigma\in\{-1,1\}^N}\exp\Big(\sum_i b_iJ_i X_i(\sigma)\Big),
 \qquad p(b)=\E\log Z_b,\qquad P(s)=p(\sqrt{s}).
\end{equation}
The square root acts coordinatewise. Inverse temperature is included in the strengths $b_i$. Singletons give independent centered Gaussian fields. There are no deterministic interactions or fields. Brackets denote Gibbs expectation given all the disorder, with different samples independent under the brackets. We use $\preceq$ for the positive semidefinite order.

\begin{theorem}\label{th:main}
For \eqref{eq:model}, $P$ is jointly concave on the closed nonnegative orthant. If the subsets are distinct and nonempty, $-\nabla^2 P$ is positive definite at every point, with derivatives taken from within the orthant on its faces. For all real strengths,
\[
 0\preceq \nabla^2p(b)\preceq \diag\big(1-\E\av{X_i}^2\big)\preceq I .
\]
\end{theorem}

The key step is to sample the disorder and then two configurations. Given the pair, the conditional density of the disorder contains the factor $Z_b^{-2}$. Its negative log has Hessian at least the identity. Multiplying every spin by the product of the two sampled spins at that site exchanges the configurations. The corresponding change of signs in the disorder centers exactly the linear statistic whose second moment gives the strength Hessian. Applying the Brascamp--Lieb variance inequality before averaging gives the diagonal upper bound in Theorem~\ref{th:main}. Gaussian integration by parts identifies the diagonal term to subtract when changing variables from strengths to variances. Keeping the full inverse Hessian gives quantitative strictness.

The argument extends to compact spin spaces if each pair can be exchanged by a measure-preserving map acting orthogonally on every interaction block. This includes finite spherical mixed $p$-spin systems. On the Ising cube we can average variances over site permutations at fixed total variance for each subset size. This gives the graph comparison above and exact superadditivity for mixtures on distinct subsets with total variance $Na_p$ at each order $p$, including odd orders.

For the site overlap $R=N^{-1}\sigma\cdot\tau$ in a Gaussian bond model, let $u$ be the variance of independent centered Gaussian fields on the sites, shared between the samples. We obtain $\E\av R_u\ge4^{-4/3}\E\av{R^2}_0$ whenever $Nu\ge(\log4)/3$. On free nearest-neighbor squares in two dimensions, a right derivative of $1/2$ at $u=0$ for the limiting pressure per site would therefore imply $\E\av{R^2}_0\to0$. Its value at low temperature remains open here.

\paragraph{Related work.}
Auffinger and Chen proved the concavity in squared inverse temperature conjectured by Guerra for the limiting mixed $p$-spin pressure via the Parisi PDE \cite[Theorems 1 and 2]{ac}. Their duality principle uses joint concavity as a hypothesis and treats the limiting spherical case in several coordinates \cite[Theorem 1(ii) and \S2.2.3]{dual}. Ho establishes functional concavity for the time-changed Parisi PDE \cite[Theorem 3.1 and Remark 3.2]{ho}. Our argument applies directly to finite systems, down to a separate variance for each bond.

For interaction derivatives see Contucci and Lebowitz \cite[(2.10), (3.34)]{cl} and the entrywise bounds of Okuyama and Ohzeki \cite[(9), (52)]{oo}. A semidefinite inequality imposes no common sign on mixed entries. Contucci, Unguendoli and Vernia \cite[\S2]{cuv} illustrate changes of sign with binary disorder. Two-sample disorder weights also occur in \cite[proof of Proposition 2.1]{cmr}. Boursier and Mourrat \cite[\S5, proof of Proposition 5.4]{bm} use conditional log-concavity and Brascamp--Lieb after observing one sample in a model with external fields. Here the difference between two samples selects a centered direction for every perturbation of the strengths.

\section{Conditioning on two samples}

Let $\mu$ be a nonzero finite positive measure on a compact metric space and let $X_i$ be continuous maps into $\mathbb R^{k_i}$. Replace the sum in \eqref{eq:model} by integration against $\mu$ and $J_iX_i$ by the inner product of a standard Gaussian vector $J_i$ with $X_i$. The blocks are independent. Assume that for each $\sigma,\tau$ in the support of $\mu$ there is a measurable $\mu$-preserving transformation $T$ of the support interchanging them, with
\[
 X_i(T\eta)=U_i X_i(\eta)
\]
for every $\eta$ in the support and orthogonal matrices $U_i$ depending on the pair. Thus $\|X_i\|^2$ is constant, say $c_i$. Write $X$ for the concatenation of the blocks, $C=\Cov(X\mid J)$ for its Gibbs covariance and $v_i=\E\tr C_{ii}$ for the mean trace of its $i$th diagonal block. For a vector $w$ of block coefficients put $D_w=\bigoplus_i w_i I_{k_i}$.

\begin{theorem}\label{th:swap}
Under this exchange assumption, $P$ is jointly concave and
\begin{equation}\label{eq:str}
 0\preceq \nabla^2p\preceq\diag(v_i)\preceq\diag(c_i).
\end{equation}
More precisely, for every deterministic $w$,
\begin{equation}\label{eq:matrix}
 w^\top \nabla^2 p\, w\le
 \E\tr\big[D_w C D_w (I+2D_b C D_b)^{-1}\big].
\end{equation}
\end{theorem}

\begin{proof}
Given two samples $\sigma,\tau$, the conditional density of $J$ is proportional to $e^{-W(J)}$ where
\[
 W(J)=\tfrac12\|J\|^2+2\log Z_b(J)-J^\top D_b(X(\sigma)+X(\tau)),
 \qquad
 \nabla_J^2W=I+2D_b C D_b .
\]
This density follows directly by multiplying the two Gibbs densities by the Gaussian density. It defines a conditional law for every pair in the support. Set $\Delta=X(\sigma)-X(\tau)$ and $U=\bigoplus_i U_i$. The substitution $J\mapsto UJ$ preserves $Z_b$ since the law of $UX$ under normalized $\mu$ is the law of $X$. Both $U$ and $U^\top$ fix the sum of the two feature vectors and negate $\Delta$. They commute with every $D_w$. Hence $W(UJ)=W(J)$ and $J^\top D_w\Delta$ has conditional mean zero. This is a pointwise argument for each pair and requires no measurable choice of $T$.

The Brascamp--Lieb variance inequality in the form of \cite[(1.3)]{ccl} now yields
\[
 \E[(J^\top D_w\Delta)^2\mid\sigma,\tau]\le
 \E[\Delta^\top D_w(I+2D_b C D_b)^{-1}D_w\Delta\mid\sigma,\tau].
\]
Indeed $W$ is smooth with Hessian at least $I$, and the density has Gaussian tails up to a linear tilt since the features are bounded. The linear test is square integrable. One can first multiply it by a smooth cutoff on a ball of radius $2R$ equal to one up to radius $R$, with gradient $O(1/R)$, then pass to the limit by dominated convergence.

After averaging, condition back on $J$ and use $\E[\Delta\Delta^\top\mid J]=2C$. Half the left side is $\E[J^\top D_w C D_w J]=w^\top\nabla^2p\,w$ by differentiation. Half the right side is the bound in \eqref{eq:matrix}. Replacing the inverse by $I$ gives \eqref{eq:str}, since $C$ is positive semidefinite and $\tr C_{ii}=c_i-\|\av{X_i}\|^2$.

Gaussian integration by parts gives $\partial_{b_i}p=b_i v_i$. The chain rule with $B=\diag(b_i)$ and $s_i=b_i^2>0$ gives
\begin{equation}\label{eq:chain}
 \partial_{s_i}P=\tfrac12v_i,\qquad
 \nabla^2p=\diag(v_i)+4 B(\nabla^2P) B .
\end{equation}
Thus $\nabla^2P\preceq0$ on the interior. Continuity gives concavity on the closed orthant.

For clarity, the derivatives here extend continuously to its faces. With $h_i=b_iJ_i$, each variance derivative inside a Gaussian average applies $\tfrac12\Delta_{h_i}$ to the integrand by integration by parts, where $\Delta_{h_i}$ is the block Laplacian. All positive-order derivatives of $\log Z$ in $h$ are bounded at each fixed order since they are finite combinations of means of bounded products. The Gaussian averages of these derivatives are continuous up to zero variance. The fundamental theorem of calculus then identifies the limits with the corresponding one-sided derivatives. The same boundedness and Gaussian moments justify differentiation in $b$.
\end{proof}

On the sign cube the transformation $\eta_x\mapsto\sigma_x\tau_x\eta_x$ acts on each monomial by the sign $X_i(\sigma)X_i(\tau)$. This proves the concavity and strength bounds of Theorem~\ref{th:main}. For uniform measure on the sphere of radius $\sqrt N$, take
$X_p(\sigma)=N^{(1-p)/2}\sigma^{\otimes p}$ for finitely many positive integers $p$. The corresponding Gaussian field at unit strength has covariance $N(\sigma\cdot\tau/N)^p$. Reflection across the hyperplane perpendicular to $\sigma-\tau$ exchanges distinct points and acts orthogonally on every tensor power. The identity suffices for equal points. Theorem~\ref{th:swap} gives joint concavity in the mixture variances at each $N$, hence also for any finite pointwise limit of the pressures per site.

\section{Strict curvature for Ising interactions}

Return to \eqref{eq:model}. Write $m=\av X$, $M=\diag(m)$, $S=\diag(s_i)$, and let $\circ$ denote entrywise multiplication. Define
\[
 K=C^{1/2}(I+2C^{1/2} S C^{1/2})^{-1}C^{1/2}.
\]

\begin{proposition}\label{prop:strict}
For arbitrary Ising monomials,
\begin{equation}\label{eq:strict}
 -\nabla^2P=\tfrac12\E[C\circ C]-\E[M C M]\succeq\tfrac12\E[C\circ K].
\end{equation}
If the monomials are distinct and nonconstant, the matrix on the right is positive definite.
\end{proposition}

\begin{proof}
We have $\partial_{s_i}P=(1-\E m_i^2)/2$. Since $X_j^2=1$,
$\partial_{h_j}m_i=C_{ij}$ and $\partial_{h_j}^2m_i=-2m_jC_{ij}$. Applying the variance derivative to $m_i^2$ proves the identity. For the inequality, the right side of \eqref{eq:matrix} is the quadratic form of $\E[C\circ(I+2BCB)^{-1}]$. Use
\[
 I-(I+2BCB)^{-1}=2 B K B
\]
and subtract this upper bound on $\nabla^2p$ from $\diag(v_i)=\E[C\circ I]$. Equation~\eqref{eq:chain} gives \eqref{eq:strict} by congruence in the interior, then by continuity everywhere. Distinct nonconstant monomials are orthogonal to one another and to constants under the uniform measure. The Gibbs measure has full support, so $C$ is positive definite, as is $K$. The Schur product is a principal submatrix of their tensor product. This proves the remaining assertion of Theorem~\ref{th:main}.
\end{proof}

\begin{theorem}\label{th:degree}
For one interaction per edge of a simple graph of maximum degree at most $d$, with no other terms and $0\le b_e^2=s_e\le T<\infty$, there is $c(d,T)>0$ independent of the graph such that
\begin{equation}\label{eq:degree}
 \nabla^2p(b)\succeq c(d,T)I,\qquad -\nabla^2P(s)\succeq c(d,T)I .
\end{equation}
\end{theorem}

\begin{proof}
We may take $d\ge1$. Color the edges with $k=k(d)$ colors so that no endpoints of different edges of a single color coincide or are adjacent. Greedy coloring works because the edges in conflict with a given edge must touch one of its endpoints or a neighbor of one. At fixed disorder call an edge good if $1/2\le |J_e|\le1$ and every other edge incident to either endpoint has $|J_f|\le1$. Let $\Pi$ be the diagonal projection onto good edges. Each edge is good with probability at least $\rho(d)>0$.

In a fixed color condition on the spins outside the endpoint pairs of its good edges. Those pairs are conditionally independent. Each of the four states on a pair has conditional probability at least $e^{-4d\sqrt T}/4$, since at most $2d$ terms involving it have magnitude at most $\sqrt T$ each. The part of $a^\top X$ depending on this pair is the sum of $a_e$ times the spin product and two linear terms, up to a constant. Minimizing the second moment about constants and comparing with uniform spins gives conditional variance at least $e^{-4d\sqrt T}a_e^2$ on the pair. Summing over pairs, using the law of total variance and averaging over colors yields
\[
 C\succeq c_0\Pi,\qquad c_0=e^{-4d\sqrt T}/k .
\]
Since $\nabla^2p=\E[\diag(J)C\diag(J)]$, its lower bound follows with constant $\rho(d)c_0/4$. Also
\[
 K\succeq C(I+2TC)^{-1}\succeq \frac{c_0}{1+2Tc_0}\Pi .
\]
The first step uses $S\preceq TI$. For the second, when $T>0$ write the middle expression as $[I-(I+2TC)^{-1}]/(2T)$ and use inverse order. The case $T=0$ is immediate. By positivity of Schur multiplication with a positive semidefinite matrix,
$C\circ K\succeq c_0^2\Pi/(1+2Tc_0)$. Now average and use \eqref{eq:strict}.
\end{proof}

\paragraph{Mean link overlap.}
For a graph with nonempty edge set $E$ and common variance $s$ define
$q(s)=|E|^{-1}\sum_e\E\av{X_e}^2$. This is the mean overlap of the bond products of two Gibbs samples. By \eqref{eq:chain} the pressure per edge along this ray has derivative $(1-q(s))/2$. Equations \eqref{eq:degree} and \eqref{eq:chain}, using also $\nabla^2p\succeq0$, give
\begin{equation}\label{eq:link}
 2c(d,T)\le q'(s)\le \frac{1-q(s)}{2s}\qquad (0<s\le T).
\end{equation}
The lower bound integrates down to $s=0$, where $q(0)=0$. These inequalities concern the mean. In \eqref{eq:strict} the subtraction of $\E[MCM]$ prevents a direct upper bound on the sum of squared bond covariances from an upper bound on $-\nabla^2P$.

\section{Averaging the variances over permutations}

Use one coordinate for each nonempty subset, assigning variance zero to missing terms. Let $\bar s$ be the vector of averages within each subset size. This is the mean of $\pi s$ over uniform site permutations $\pi$. Since $P(\pi s)=P(s)$, Theorem~\ref{th:main} gives
\begin{equation}\label{eq:perm}
 P(\bar s)\ge P(s).
\end{equation}
The inequality is strict unless $s=\bar s$. A quantitative estimate is possible even if the symmetrized graph has diverging degree.

\begin{theorem}\label{th:gap}
Suppose $N\ge2$ and only pairs have positive variance, on a graph of maximum degree at most $d$, with $s_e\le T$. Then
\[
 P(\bar s)-P(s)\ge \tfrac14 c(2d,T)\|s-\bar s\|^2.
\]
In particular, for $m$ edges of variance $v>0$ the bound is
$\tfrac14 c(2d,T)v^2m(1-m/\binom N2)$.
\end{theorem}

\begin{proof}
For each permutation, the union of the two supports of $s$ and $\pi s$ has degree at most $2d$. Hence $P(t)+c(2d,T)\|t\|^2/2$ is concave on the segment between them. At the midpoint,
\[
 P(\bar s)\ge P((s+\pi s)/2)\ge P(s)+\tfrac18 c(2d,T)\|s-\pi s\|^2 .
\]
Here the first inequality follows from \eqref{eq:perm} because every midpoint has the same symmetrization. Averaging the final squared distance gives $2\|s-\bar s\|^2$. The formula for equal occupied variances follows by expanding this norm.
\end{proof}

For bounded degree and $m$ proportional to $N$, this gives a gap of order $N$ at fixed $v>0$. The matching order upper bound follows from $0\le\partial_{s_e}P\le1/2$ and the total variance. A related finite-size pressure comparison for even orders is due to Franz and Toninelli \cite[\S III, (28)]{ft}, who treat periodic Kac profiles constructed from a kernel with a convention allowing repeated indices. Here the variance can be placed on arbitrary subsets.

\subsection*{Exact superadditivity for distinct indices}

Fix $a_1,\ldots,a_k\ge0$. At size $N\ge k\ge1$ give each $p$-element subset variance $Na_p/\binom Np$ for $1\le p\le k$, and denote the resulting pressure by $D_N$. Let $F_N$ be the pressure when each ordered $p$-tuple, with repetitions allowed, carries independent Gaussian variance $a_p N^{1-p}$ multiplying its spin product.

\begin{theorem}\label{th:super}
For $n,m\ge k$ we have $D_{n+m}\ge D_n+D_m$. Moreover
\[
 |F_N-D_N|\le \tfrac12\sum_{p=1}^k a_p\binom p2,\qquad
 \lim_{N\to\infty}\frac{F_N}N=\lim_{N\to\infty}\frac{D_N}N
 =\sup_{N\ge k}\frac{D_N}N .
\]
\end{theorem}

\begin{proof}
Put independent systems of sizes $n$ and $m$ on disjoint blocks. Their log partition functions add. The total variance of the $p$-sets is $(n+m)a_p$, so averaging the variances over permutations gives exactly the system defining $D_{n+m}$. Apply \eqref{eq:perm}.

Jensen's inequality in the disorder and then for the logarithm gives
$N\log2\le D_N\le N(\log2+\tfrac12\sum_p a_p)$. For fixed $n\ge k$ split large $N$ into blocks of size $n$ leaving a remainder of size between $k$ and $k+n-1$. Superadditivity yields $\liminf D_N/N\ge D_n/n$.

In the ordered model, injective tuples distribute their variance uniformly on the $p$-sets. The remaining tuples carry total variance at most $a_p\binom p2$ by a union bound on collisions. Starting from the injective terms alone, either add the remaining tuples or distribute their variance uniformly on the $p$-sets. The former gives $F_N$ and the latter $D_N$. By \eqref{eq:chain} both additions increase the pressure by between zero and half the added variance, even for monomials that reduce to constants. This proves the comparison and the common limit.
\end{proof}

Guerra and Toninelli \cite[Theorem 1 and \S4.1]{gt} prove superadditivity for the Sherrington--Kirkpatrick model and treat even distinct-index interactions with a bounded error in the total pressure under a different normalization. Panchenko \cite[Theorem 1]{pan} identifies the limiting pressure for the usual mixed model including odd orders. Theorem~\ref{th:super} concerns the exact finite-size inequality for $D_N$. Its proof needs no convexity of the overlap polynomial on negative arguments. The comparison with $F_N$ only gives a bounded error for that convention.

\section{The site overlap in a small common field}

Take \eqref{eq:model} with pair interactions only on $N$ sites, with no field initially. Add $\sqrt u\,g\cdot\sigma$ to the exponent, where the $g_i$ are independent standard normals independent of the bonds. The two samples see the same $g$. With $R=N^{-1}\sigma\cdot\tau$, write
\[
 M_N(u)=\E\av R_u=\frac1N\sum_i\E\av{\sigma_i}_u^2,\quad
 Q_N(u)=\E\av{R^2}_u,\quad f_N(u)=\frac1N\E\log Z(u).
\]
The expectation includes the field. Direct coupling of two replicas gives another way to detect overlap fluctuations, as in Itoi, Mukaida and Tasaki \cite[Theorem 3.1]{imt}. For independent site fields at the scale $u$ proportional to $1/N$, Chatterjee \cite[Theorems 2.1 and 2.3]{ch} obtains detailed limiting overlap laws for a low-temperature ferromagnet. Our estimate is a finite-volume inequality for Gaussian bonds.

\begin{theorem}\label{th:field}
The function $M_N$ is nondecreasing, $f_N'=(1-M_N)/2$, and
\begin{equation}\label{eq:field}
 M_N(u)\ge 4^{-4/3} Q_N(0)\qquad\text{if }Nu\ge(\log4)/3 .
\end{equation}
\end{theorem}

\begin{proof}
Apply Theorem~\ref{th:main} and \eqref{eq:chain} to the singleton interactions along their common variance ray. This gives the derivative and monotonicity. Let $m$ and $C$ now denote the spin mean vector and spin covariance matrix at fixed bonds and field. The identity in \eqref{eq:strict} restricted to the singletons and the expansion of $\|C+mm^\top\|_{\rm F}^2$ give
\[
 NM_N'(u)=\E[\tr C^2-2m^\top C m],\qquad
 N^2 Q_N(u)=\E[\tr C^2+2m^\top C m+\|m\|^4].
\]
Since $m^\top C m\le(\tr C)\|m\|^2=(N-\|m\|^2)\|m\|^2$, it follows that
$M_N'\ge N(Q_N-4M_N)$.

For fixed bonds, the factor multiplying the zero-field probability of a given pair is
\[
 \frac{\exp(\sqrt u\,g\cdot(\sigma+\tau))}
      {\av{\exp(\sqrt u\, g\cdot\sigma')}_0^2}.
\]
Its expectation in $g$ is at least $e^{-Nu}$. Indeed the mean log numerator is zero and the mean log denominator is at most $Nu$ by Jensen applied before squaring, since $\E_g\av{\exp(\sqrt u\,g\cdot\sigma')}_0=e^{Nu/2}$. Apply Jensen again to exponentiate. Multiplying by $R^2$ and averaging gives $Q_N(u)\ge e^{-Nu}Q_N(0)$. Spin-flip symmetry gives $M_N(0)=0$, so integration yields
\[
 M_N(u)\ge \tfrac13(e^{-Nu}-e^{-4Nu})Q_N(0).
\]
Evaluate at $Nu=(\log4)/3$ and use monotonicity thereafter.
\end{proof}

\begin{corollary}\label{cor:order}
On free $L$ by $L$ squares with nearest-neighbor bonds of common fixed finite variance $\beta^2$ and $N=L^2$, let $f(u)=\lim_{L\to\infty} f_N(u)$. This limit exists and
\[
 4^{-4/3}\limsup_{L\to\infty}Q_N(0)\le 1-2 f'_+(0).
\]
\end{corollary}

\begin{proof}
Tile by squares of side $\ell$ and isolate the leftover sites. Deleting the bonds between tiles and those incident to the leftovers costs at most $|\beta|\E|J_e|$ per deleted bond in expected log partition. Per site the cost is $O_\beta(1/\ell+\ell/L)$, and the leftover sites contribute $O_u(\ell/L)$ since their one-site pressure is finite. Letting $L$ and then $\ell$ tend to infinity gives existence by comparison of the upper and lower limits.

As a function of strength $a$, $f_N(a^2)$ has second derivative between zero and one by \eqref{eq:str}. Its derivative therefore differs from either adjacent difference quotient of step $h$ by at most $h/2$. Passing to the pointwise limit and then taking $h\downarrow0$ gives differentiability of the limit in strength and convergence of the derivatives. Hence for each $u>0$, $M_N(u)\to1-2f'(u)$. Concavity in $u$ and $0\le f_N'\le1/2$ imply $f'(u)\to f'_+(0)$ as $u\downarrow0$. Use \eqref{eq:field} first at fixed $u>0$ and then take this last limit.
\end{proof}

Thus the maximal slope $1/2$ would imply vanishing second moment of the zero-field site overlap. The finite-volume derivative is $1/2$ at zero for every $N$. Passing that value to the limit would require control near zero in the variance variable. The uniform second derivative bound in the strength variable alone does not provide it.


\begin{thebibliography}{99}
\small
\bibitem{ac} A. Auffinger and W.-K. Chen. The Legendre structure of the Parisi formula. \arxiv{1510.03414v2}.

\bibitem{dual} A. Auffinger and W.-K. Chen. A duality principle in spin glasses. \arxiv{1605.01716v3}.

\bibitem{bm} J. Boursier and J.-C. Mourrat. Free energy of non-convex multi-species Ising spin glasses with external fields. \arxiv{2610.18350v1}.

\bibitem{ccl} E. A. Carlen, D. Cordero-Erausquin and E. H. Lieb. Asymmetric covariance estimates of Brascamp--Lieb type and related inequalities for log-concave measures. \arxiv{1106.0709v2}.

\bibitem{ch} S. Chatterjee. Features of a spin glass in the random field Ising model. \arxiv{2307.07634v3}.

\bibitem{cl} P. Contucci and J. L. Lebowitz. Correlation inequalities for spin glasses. \arxiv{cond-mat/0612371v1}.

\bibitem{cuv} P. Contucci, F. Unguendoli and C. Vernia. Lack of monotonicity in spin glass correlation functions. \arxiv{0804.3691v1}.

\bibitem{ft} S. Franz and F. L. Toninelli. Finite-range spin glasses in the Kac limit: free energy and local observables. \arxiv{cond-mat/0404132v1}.

\bibitem{gt} F. Guerra and F. L. Toninelli. The thermodynamic limit in mean field spin glass models. \arxiv{cond-mat/0204280v1}.

\bibitem{ho} F.-H. Ho. A concavity theorem for the Parisi PDE. \arxiv{2606.15432v1}.

\bibitem{imt} C. Itoi, H. Mukaida and H. Tasaki. Griffiths-type theorems for short-range spin glass models. \arxiv{2310.04775v2}.

\bibitem{oo} M. Okuyama and M. Ohzeki. Upper bound on the second derivative of the quenched pressure in spin-glass models: weak Griffiths second inequality. \arxiv{2005.06757v1}.

\bibitem{pan} D. Panchenko. The Parisi formula for mixed $p$-spin models. \arxiv{1112.4409v2}.

\bibitem{cmr} Y. R. Pei. At most two infinite blue clusters in the CMR representation of the Edwards--Anderson spin glass. \arxiv{2605.17338v2}.
\end{thebibliography}
\end{document}